\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cU}{\mathcal U}
\newcommand{\one}{\mathbb I}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}

\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Residual symmetry under finite correlated catalysis:\\ a compact Lie group criterion and retained-memory bounds}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\hypersetup{pdftitle={Residual symmetry under finite correlated catalysis: a compact Lie group criterion and retained-memory bounds},pdfauthor={Mark Gladden},pdfsubject={Quantum asymmetry, finite correlated catalysis and retained catalyst dimension}}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We characterize quantum-state conversion under compact Lie group covariance with a finite catalyst returned exactly while correlations with the output are allowed. The closure of attainable targets consists precisely of states invariant under $H_\rho\cap G_0$, where $H_\rho$ is the full source stabilizer and $G_0$ is the ambient identity component. Every positive-definite target in this set is attained exactly, with a separable joint output and arbitrarily small correlations. The necessity argument protects discrete residual symmetries inside $G_0$ and proves the integer coherence-mode converse conjectured by Takagi and Shiraishi. For sufficiency, one shared orbit-estimation law supports exact correction of the preparation state and exact return of the whole cyclic catalyst. Reversible compression of this joint output gives a family with retained catalyst dimension $O(\delta^{-2p})$ at correlation tolerance $\delta$, where $p=d_S(d_S+1)/2+d_T(d_T+1)/2-1$ and $d_S,d_T$ are the source and target dimensions. The bound holds for fixed source, representations and positive-definite target, and counts sufficient retained Hilbert-space dimension. A same-stabilizer pure target demonstrates the distinction between closure and exact boundary conversion.
\end{abstract}
\vspace{1em}]

\section{Introduction}
Can an exactly returned finite reference supply a symmetry that the source does not break? For time translations, the simplest test asks whether coherence at frequency $2\omega$ can enable coherence at $\omega$. The source breaks continuous time-translation symmetry but retains a discrete half-period symmetry. We show that allowing correlations with a finite catalyst does not remove this obstruction, even when the correlations can be arbitrarily small.

Finite-reference no-broadcasting theorems prohibit generating asymmetry from a symmetric source while retaining the reference state~\cite{lostaglio2019,marvian2019}. Correlated catalysis nevertheless enables coherence amplification~\cite{ding2021,takagi2022,shiraishi2024,kondra2024}. Takagi and Shiraishi's Conjecture~5 formulates an integer-mode criterion for this model~\cite{takagi2022}. Shiraishi and Takagi subsequently proved its sufficient direction, including full-rank exact conversion with arbitrarily small correlations, and a necessary rational-mode condition; their Conjecture~S.30 asks for the remaining integer-mode converse~\cite{shiraishi2024}. We establish that converse as a consequence of a compact Lie group classification.

Our principal result is that the protected subgroup is $H_\rho\cap G_0$. Thus, for connected $G$, the \emph{entire} source stabilizer survives, including its disconnected components. Its invariance is also sufficient for arbitrary target accuracy and for exact conversion to any full-rank target. Stabilizers and orbits are established descriptors of asymmetry~\cite{hebdige2019}; the result here is their necessity and sufficiency under exact whole-catalyst return. The distinction is operational: a mixed spin can be converted exactly to a more polarized mixed spin with the same stabilizer, but not to the corresponding pure spin. Section~\ref{sec:consequences} develops this example and the frequency obstruction before the proofs.

The necessity proof separates stationary central sectors using \emph{all powers of the full charge before restriction to the stationary support}. The fixed-point structure is standard~\cite{blumekohout2010}. The compressed first-charge analysis of Mohammady, Miyadera, and Loveridge~\cite[Appendix~M.2, Lemma~M.4]{mohammady2023} is a close antecedent; the all-power step is what controls residual elements whose generating path need not fix the source.

The constructive ingredients also have established precedents: estimation followed by preparation~\cite{narasimhachar2014}, marginal-to-catalytic cycling~\cite[Proposition~S.23]{shiraishi2024}, also used in~\cite[Supplemental Proposition~1]{ganardi2024}, convex-interior exactification~\cite{wilming2022}, and Schur-multiplicity compression~\cite{yang2016}. Here one seed-independent orbit law joins a cycle on the actual source and target representations to a finite-sample correction of the preparation state. Distinct source and target systems are already allowed in the earlier cycling result~\cite[paragraph following Proposition~S.23]{shiraishi2024}; the direct sum here makes their retained physical storage explicit. We then verify reversible compression of the \emph{whole joint output}, not just its catalyst marginal, and combine it with a fixed-source estimation bound. This gives a polynomial retained-memory bound for the same protocol, with a sample prescription using the actual minimum target eigenvalue and a comparison constant fixed by the source and representations.

Theorem~\ref{thm:classification} classifies attainable targets; Theorem~\ref{thm:memory} bounds retained memory for one construction. Sections~\ref{sec:necessity} and~\ref{sec:construction} explain stationary central weights and the common law. The supplement develops the compression spaces.

\section{Model and conversion criterion}\label{sec:model}
\begin{figure*}[t]
\centering
\includegraphics[width=0.93\textwidth]{figures/conversion_criterion.pdf}
\caption{Two consequences of Theorem~\ref{thm:classification}. (a) Coherence only at $2\omega$ retains a half-period symmetry. Exact catalyst return cannot produce the missing qubit mode $\omega$: for $\sigma=(\one+rX)/2$, $0<r\le1$, the trace-distance error is at least $r/2$. (b) For the fundamental $SU(2)$ action, $\rho_a$, the mixed target $\sigma_b=\rho_b$, and the pure north pole share a stabilizer, where $\rho_t=(\one+tZ)/2$ and $0<a<b<1$. Mixed-state amplification is exact with arbitrarily small separable correlations; the pure target is not exactly reachable from $\rho_a$. Section~\ref{sec:consequences} derives these examples. The boundary claim concerns the displayed conversion.}
\label{fig:criterion}
\end{figure*}
Let $G$ be a compact Lie group, with identity component $G_0$. Systems $S$ and $T$ have finite, nonzero dimensions $d_S,d_T$ and ordinary continuous unitary representations $U_S,U_T$. Write $\cU_A(g)(X)=U_A(g)XU_A(g)^*$, $\rho_g=\cU_S(g)(\rho)$, and
\begin{equation}
 H_\rho=\{g\in G:\cU_S(g)(\rho)=\rho\},\qquad H_*=H_\rho\cap G_0.\label{eq:stabilizer}
\end{equation}
For a target state $\sigma$, write $H_\sigma=\{g\in G:\cU_T(g)(\sigma)=\sigma\}$. A catalyst consists of a finite system $C$, an ordinary continuous representation $U_C$, and a density matrix $\tau$. An admissible operation is a completely positive trace-preserving (CPTP) map $\Lambda:\cB(S\otimes C)\to\cB(T\otimes C)$ satisfying, on all input operators,
\begin{equation}
 \Lambda\circ(\cU_S(g)\otimes\cU_C(g))
 =(\cU_T(g)\otimes\cU_C(g))\circ\Lambda.\label{eq:covariance}
\end{equation}
For the specified source $\rho$, the actual output obeys
\begin{equation}
 \omega_{TC}=\Lambda(\rho\otimes\tau),\qquad
 \omega_C=\tau,\qquad \omega_T=\sigma'.\label{eq:return}
\end{equation}
The return condition concerns the \emph{entire} catalyst, including every flag and reference register. If $C=C_1\otimes C_2$, returning only the two individual marginals while changing their joint state would not suffice. This distinguishes correlated catalysis from the weaker marginal-catalyst model~\cite{takagi2022}. Return is required for the specified $\rho\otimes\tau$, whereas covariance holds on every input operator. Exact return throughout a neighborhood of preparation errors is a stronger condition~\cite{son2026} and is not asserted here. Correlations in $\omega_{TC}$ are allowed. We write $D(X,Y)=\frac12\norm{X-Y}_1$, use natural logarithms, and denote the binary entropy by $h_2(x)=-x\log x-(1-x)\log(1-x)$.

Let $\cA_G(\rho;T)$ be the set of exactly obtainable $\sigma'$ as all such finite catalysts and channels vary, and let
\begin{equation}
 \cD_{H_*}(T)=\{\sigma\in\cD(T):\cU_T(h)(\sigma)=\sigma\ \forall h\in H_*\}.\label{eq:allowed}
\end{equation}
Neither the catalyst dimension nor its representation is bounded uniformly over a sequence of improving accuracies.

\begin{theorem}[Residual-symmetry criterion]\label{thm:classification}
For every source density matrix $\rho$,
\begin{equation}
 \overline{\cA_G(\rho;T)}=\cD_{H_*}(T).\label{eq:classification}
\end{equation}
For every $\sigma$ in the right-hand side and every $\epsilon,\delta>0$, a finite protocol has exact catalyst return, $D(\omega_T,\sigma)<\epsilon$, a separable output across $T:C$, and
\begin{equation}
 D(\omega_{TC},\omega_T\otimes\tau)<\delta.
\end{equation}
If $\sigma>0$, the target can instead be obtained exactly, $\omega_T=\sigma$, with these last two properties and with arbitrarily small $I(T:C)_\omega$.
\end{theorem}

The source need not have full rank. Positive definiteness is a sufficient guarantee of exact attainment, not a necessary condition for every individual conversion. It cannot be dropped from a guarantee covering the entire invariant set: Section~\ref{sec:consequences} gives a same-stabilizer boundary target that is not exactly reachable. The sufficiency statement allows all covariant CPTP maps; restrictions such as thermal operations, locality, or a fixed hardware representation can introduce further obstructions. Necessity applies to every subclass of these covariant maps. Gibbs preservation alone does not imply covariance. The theorem does not cover antiunitary symmetries, general noncompact groups, or infinite catalysts.

For finite $G$, $G_0$ is trivial and a finite perfectly distinguishable group-label reference permits every conversion, including to boundary targets. This does not contradict finite-reference no-broadcasting for connected groups: a finite group admits a finite reference whose orbit states are mutually orthogonal. For disconnected compact Lie groups, the sufficient construction uses a finite induced representation; it does not assume that an arbitrary representation of $G_0$ extends to $G$.

\section{Consequences and boundaries}\label{sec:consequences}
\subsection{Integer coherence modes}
For a finite Hamiltonian with spectral projections $\Pi_E$, define
\begin{equation}
 \mathcal L(\rho)=\Span_{\mathbb Z}\{E-E':\Pi_E\rho\Pi_{E'}\ne0\}.\label{eq:modelattice}
\end{equation}
This is the algebraic integer-generated subgroup of $\mathbb R$; no topological closure is taken. It can be dense for incommensurate gaps. The occupied modes themselves are established descriptors of covariant transformations~\cite[Sec.~II, Proposition~1]{marvian2014}; correlated catalysis makes their integer span the relevant obstruction here.
For any proposed finite protocol, first subtract one reference energy from each Hamiltonian; these scalar shifts do not change conjugation or covariance. The group $\Gamma\subset\mathbb R$ generated by all source, target, and catalyst gaps is finitely generated and torsion free. Choose a $\mathbb Z$-basis $\beta_1,\ldots,\beta_r$ of $\Gamma$. Each shifted energy is an integer vector $m\in\mathbb Z^r$, defining the torus character $z\mapsto z^m$. The real-time curve
\begin{equation}
 t\longmapsto(e^{-it\beta_1},\ldots,e^{-it\beta_r})
\end{equation}
is dense in $\mathbb T^r$: a character constant on this curve would give an integer relation among the basis frequencies. Covariance therefore extends by continuity to this connected compact group.

Under this identification, the source stabilizer is the annihilator of the subgroup of $\mathbb Z^r$ generated by its occupied characters. The annihilator of that stabilizer is the same subgroup, including its unsaturated integer structure. Double annihilation and Theorem~\ref{thm:classification} give
\begin{equation}
 \mathcal L(\sigma')\subseteq\mathcal L(\rho)\label{eq:integerconverse}
\end{equation}
for every exact-return target marginal. This proves the integer-mode necessity in Shiraishi--Takagi, Conjecture~S.30 (the strong version of mode no-broadcasting)~\cite{shiraishi2024}. For a fixed target Hamiltonian, forbidden coherence blocks are a finite collection of closed linear constraints independent of the catalyst, so the restriction persists under trace-norm limits. Together with the established sufficient direction, or with Section~\ref{sec:construction}, it completes the approximate-conversion criterion of Takagi--Shiraishi, Conjecture~5~\cite{takagi2022}, and its full-rank exact-conversion counterpart. The torus closure is needed: incommensurate finite spectra may have no nonzero common literal time period.

For a common Hamiltonian with commensurate gaps and a source whose shortest period equals its fundamental period, Shiraishi's covariant Gibbs-preserving theorem characterizes approximate correlated-catalytic conversion by free-energy order; strict free-energy decrease and a full-rank target give exact conversion~\cite[Theorem~1]{shiraishiCGPO2025}. Shiraishi and Takagi's thermal-operation result assumes integer resonant-mode inclusion~\cite{shiraishi2025}. The converse here establishes that mode obstruction for all time-covariant maps; sufficiency under either additional thermodynamic restriction remains the content of those separate results.

For example, let $Q_S=\omega\,\operatorname{diag}(0,1,2)$ and
\begin{equation}
 \rho=\frac{\one_3}{3}+\varepsilon(\ket0\bra2+\ket2\bra0),
 \quad 0<\varepsilon<1/3.
\end{equation}
A qubit target with $Q_T=\omega\,\operatorname{diag}(0,1)$ and $\sigma=(\one+rX)/2$, $0<r\le1$, breaks the source's symmetry at time $\pi/\omega$. Every obtainable target is diagonal, so its distance from $\sigma$ is at least $r/2$, attained by $\one/2$. Rational spans alone do not distinguish these two mode sets.

\subsection{Optimal approximation and exact boundary targets}
The closure theorem also determines the best target error:
\begin{equation}
 \inf_{\sigma'\in\cA_G(\rho;T)}D(\sigma',\sigma)
 =\min_{x\in\cD_{H_*}(T)}D(x,\sigma).\label{eq:besterror}
\end{equation}
The minimum on the right exists by compactness. The infimum on the left need not be attained when its minimizer is rank deficient. The theorem identifies the convex set over which the optimization is performed; it does not assert that a subgroup twirl is always a nearest point in trace distance.

The fundamental $SU(2)$ representation exhibits both a genuine catalytic gain and its boundary. Let $\rho_a=(\one+aZ)/2$ and $\sigma_b=(\one+bZ)/2$, with $0<a<b<1$. Both states have the same stabilizer, so Theorem~\ref{thm:classification} permits an exact conversion with arbitrarily small separable correlations. Without a catalyst this conversion is impossible: the symmetric-logarithmic-derivative quantum Fisher information for rotations generated by $X/2$ is $a^2$ at the source and $b^2$ at the target, whereas a covariant channel cannot increase it~\cite{kondra2024}. The pure limit $\ket0\bra0$ has the same stabilizer but is not exactly reachable with a finite exactly returned catalyst. A pure target marginal would force the final joint state to be a product. Additivity and covariance monotonicity of the symmetric-logarithmic-derivative quantum Fisher information for generator $X/2$ would then allow cancellation of the finite catalyst's contribution, requiring $a^2\ge1$, a contradiction. Thus arbitrary accuracy and full-rank exactness cannot be replaced by exact reachability of the entire invariant set. Small correlations do not imply a small catalytic effect: neither the catalyst size nor its representation is fixed as the requested correlation tends to zero.

Exact marginal return also does not imply independent successive outputs. Reusing the catalyst can propagate correlations to earlier targets. Small separable correlations are an operational guarantee for each constructed joint state, not an assertion of a product output process. Related distinctions between covariant catalysis and correlations are developed by van Luijk, Werner, and Wilming~\cite{vanluijk2023}.

\section{Exact return preserves residual symmetry}\label{sec:necessity}
We first show $\cA_G(\rho;T)\subseteq\cD_{H_*}(T)$. Keep the actual channel and source fixed and define
\begin{equation}
 \Phi(X)=\Tr_T\Lambda(\rho\otimes X),\qquad
 \Omega(X)=\Tr_C\Lambda(\rho\otimes X).\label{eq:induced}
\end{equation}
The catalyst is stationary for $\Phi$. This induced channel need not be $G$-covariant: only elements of $H_\rho$ give the covariance needed below. The proof has two parts. First, conservation separates the stationary central sectors under every element of $G_0$. Second, a stationary catalyst can influence the emitted target only through the weights of these sectors. A residual symmetry cannot change those weights and therefore cannot change the target. Applying a connected-group no-broadcasting theorem directly to $H_\rho$ would miss the case in which $H_\rho$ is disconnected.

\subsection{Stationary support and central sectors}
Let $P$ project onto the span of the supports of all stationary states of $\Phi$. A finite mixture of stationary states is faithful on $PC$. The channel preserves $PC$: every Kraus operator maps $PC$ into itself, so a Stinespring isometry maps $PC$ into $PC$ tensored with its environment. The fixed points of the restricted dual channel form a finite-dimensional $C^*$-algebra
\begin{equation}
 \mathcal F=\Fix(\Phi_P^*)\simeq
 \bigoplus_a\cB(L_a)\otimes\one_{R_a}.\label{eq:fixedalgebra}
\end{equation}
These are the standard stationary-support conclusions of the fixed-point theorem~\cite[Theorem~5]{blumekohout2010}. They also follow from the Schwarz inequality: its positive defect has zero expectation in a faithful stationary state and therefore vanishes.

Let $P_a$ be the minimal central projections of $\mathcal F$. For a Stinespring isometry $W$ of the source-induced channel, restricted to $PC$, the multiplicative-domain identity gives
\begin{equation}
 (P_a\otimes\one)W=WP_a.\label{eq:sectorpreserve}
\end{equation}
Thus different stationary central sectors cannot be mixed by this isometry. No charge-invariance of $P$ or $P_a$ is assumed.

\subsection{Full-charge separation}
A finite covariant Stinespring dilation of $\Lambda$, with tensor factors reordered, is an intertwining isometry
$V:C\otimes S\to C\otimes B$, where $B=T\otimes E$ contains the target and an environment. Along any one-parameter subgroup of $G$, let $Q_C,Q_S,Q_B$ be the corresponding self-adjoint generators. Then
\begin{equation}
 (Q_C\otimes\one+\one\otimes Q_B)V
 =V(Q_C\otimes\one+\one\otimes Q_S).\label{eq:charge}
\end{equation}
Purify $\rho$ on $S\otimes R$, with $R$ inert, and insert the purification into $V$ to obtain $W:C\to C\otimes B\otimes R$. Define $\mu_j=\Tr(\rho Q_S^j)$, including $\mu_0=1$. Full covariance supplies the unitary intertwiner and hence every total-charge moment; conservation of its expectation alone would not suffice. Taking powers of the \emph{full} intertwining identity yields
\begin{align}
 &\sum_{k=0}^n\binom nk W^*(Q_C^k\otimes Q_B^{n-k}\otimes\one_R)W\notag\\
 &\hspace{2em}=\sum_{k=0}^n\binom nk\mu_{n-k}Q_C^k.\label{eq:fullmoments}
\end{align}
This remains valid for a mixed source and a rank-deficient stationary support.

\begin{lemma}[Central-sector moment separation]\label{lem:moments}
For $a\ne b$ and every integer $n\ge0$,
\begin{equation}
 P_aQ_C^nP_b=0.\label{eq:momentseparation}
\end{equation}
Consequently $P_a e^{-itQ_C}P_b=0$ for every real $t$.
\end{lemma}
\begin{proof}
The case $n=0$ is orthogonality. Write $W_P$ for the restriction of $W$ to $PC$. Sector intertwining gives, for any operator $Y$ on the other factors,
\begin{equation}
 P_aW^*(Q_C^k\otimes Y)WP_b
 =W_P^*((P_aQ_C^kP_b)\otimes Y)W_P. \label{eq:sectorcompression}
\end{equation}
The right side acts on $PC$, and the full power is formed before restriction. Suppose the conclusion holds for all lower powers and compress \eqref{eq:fullmoments} between $P_a,P_b$. Every term with $k<n$ on the left then vanishes. The corresponding lower terms on the right vanish as well. The remaining identity is
\begin{equation}
 X_n=\Phi_P^*(X_n),\qquad X_n=P_aQ_C^nP_b.
\end{equation}
But $\mathcal F$ has no off-diagonal block between distinct central projections, so $X_n=0$. The exponential conclusion follows from its convergent finite-dimensional power series.
\end{proof}
The distinction between $PQ_C^nP$ and $(PQ_CP)^n$ is essential. Compressing first can erase excursions through the transient complement and cannot justify the induction. Equally, an element of $H_*$ may be an exponential of a generator whose intermediate group elements do not fix the source. The proof needs no such intermediate invariance.

Every element of a compact connected Lie group is an exponential. Applying the lemma to the corresponding generator therefore gives
\begin{equation}
 P_aU_C(g)P_b=0\quad(g\in G_0,\ a\ne b).\label{eq:groupseparation}
\end{equation}

\subsection{The target sees only stationary central weights}
For $h\in H_*$, covariance of \eqref{eq:induced} under $h$ makes $\tau_h=U_C(h)\tau U_C(h)^*$ stationary. It also makes $P$ invariant under $U_C(h)$. Equation~\eqref{eq:groupseparation} now shows that the restriction of this unitary to $PC$ preserves each central sector. Hence
\begin{equation}
 \Tr(P_a\tau_h)=\Tr(P_a\tau)\quad\text{for all }a.\label{eq:weights}
\end{equation}
The stationary states have the form $\bigoplus_a X_a\otimes\xi_a$, where each $\xi_a$ is a fixed normalized state on $R_a$, $X_a\ge0$, and $\sum_a\Tr X_a=1$. On $PC$, the Kraus operators commute with $\cB(L_a)\otimes\one$ and hence act as $\one_{L_a}\otimes K_{i,a}$ in sector $a$. A complementary-channel matrix entry on $X_a\otimes\xi_a$ is therefore proportional to $\Tr X_a$, independently of its normalized $L_a$ state. Since the actual target map $\Omega$ is a postprocessing of this complement, there are target states $\eta_a$ such that
\begin{equation}
 \Omega\!\left(\bigoplus_a X_a\otimes\xi_a\right)
 =\sum_a(\Tr X_a)\eta_a.\label{eq:centraloutput}
\end{equation}
Thus \eqref{eq:weights} implies $\Omega(\tau_h)=\Omega(\tau)$. Covariance identifies the first side with $\cU_T(h)(\omega_T)$, proving the required invariance. The invariant-state set is closed, so the same necessity holds in the closure.

\section{Construction from one orbit estimate}\label{sec:construction}
The source orbit acts as an imperfect reference for group orientation. We estimate that orientation from $n$ source copies and use the same estimate to prepare every stored target factor. Tracing out a prepared factor leaves the same distribution over orientations, making the uniform cyclic catalyst stationary. For a full-rank target, a small adjustment of the prepared state compensates exactly for the remaining estimation error. Using one law throughout preserves the return argument after this adjustment.

For sufficiency first work with $K=G_0$ and $H=H_\rho\cap K$. All statements use the full subgroup $H$, not its identity component.

\subsection{Orbit estimation and a seed-independent law}
Choose a finite informationally complete measurement on $S$. Measure $n$ copies independently and, for each finite record $x$, select a nearest point $\rho_{g_x}$ of the compact source orbit to the reconstructed matrix. A minimizer exists; only finitely many choices are needed at each $n$. For a preparation state $a\in\cD_H(T)$, prepare $\ell$ copies of $\cU_T(g_x)(a)$ and Haar-average the resulting channel over $K$. This defines a CPTP, $K$-covariant channel $F^a_{n,\ell}$ on \emph{all} inputs, not just the source tensor power. Appendix~\ref{app:estimation} gives the explicit map and its risk estimate. The informationally complete measurement specifies this averaged channel; it is not assumed to be a free operation on its own. The allowed operation is the resulting covariant CPTP map.

Let $M_x$ denote the product measurement effect for record $x$. On $\rho^{\otimes n}$ the output has a common-law form
\begin{equation}
 M^a_\ell=F^a_{n,\ell}(\rho^{\otimes n})
 =\int\theta_a(q)^{\otimes\ell}\,d\mu_n(q),\quad M^a_0=1,\label{eq:moments}
\end{equation}
where
\begin{align}
 q&=(g,x),&d\mu_n(g,x)&=\Tr(M_x\rho_{g^{-1}}^{\otimes n})\,dg,\notag\\
 W_n(g,x)&=U_T(gg_x),&\theta_a(q)&=W_n(q)aW_n(q)^*.\label{eq:commonlaw}
\end{align}
Crucially, $\mu_n$ and $W_n$ are independent of both $a$ and $\ell$. Thus tracing out one prepared factor gives $M^a_{\ell-1}$ from $M^a_\ell$ without changing the law. This consistency is the reason the cycle below returns exactly. The construction is a continuous description of a finite-dimensional channel: its Choi matrix admits a finite spectral decomposition and hence a finite Kraus realization. It requires no retained continuous classical register.

Write
\begin{equation}
 T_n(X)=\int W_n(q)XW_n(q)^*\,d\mu_n(q).\label{eq:mean}
\end{equation}
For $h\in H$, the weight in \eqref{eq:commonlaw} is unchanged by $g\mapsto hg$, while $W_n(hg,x)=U_T(h)W_n(g,x)$. Consequently the image of $T_n$ is $H$-invariant. Compact-orbit estimation gives
\begin{equation}
 \alpha_n:=\sup_{a\in\cD_H(T)}\int D(\theta_a(q),a)\,d\mu_n(q)\longrightarrow0.\label{eq:uniformrisk}
\end{equation}
Section~\ref{sec:memory} makes this convergence quantitative for the fixed source.

\subsection{Exact whole-catalyst return}
The catalyst Hilbert space is the typed direct sum
\begin{equation}
 C_n=\bigoplus_{j=0}^{n-1}S^{\otimes j}\otimes T^{\otimes(n-1-j)},\label{eq:cyclicspace}
\end{equation}
Write $C_{n,j}=S^{\otimes j}\otimes T^{\otimes(n-1-j)}$ for each block. Equip it with the corresponding tensor representation and a symmetry-invariant cyclic flag. Set
\begin{equation}
 \tau_n^a=\frac1n\bigoplus_{j=0}^{n-1}\rho^{\otimes j}\otimes M^a_{n-1-j}.\label{eq:cyclicstate}
\end{equation}
\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{figures/typed_catalyst_cycle.pdf}
\caption{The $n=4$ typed cycle in \eqref{eq:cyclicspace}. Each arrow consumes one fresh $S$ and emits one $T$; the three ordinary steps insert and emit stored factors, whereas the wrap applies $F^a_{4,4}$. The uniform flag weights make the catalyst state \eqref{eq:cyclicstate} stationary. Four copies are illustrative, not a tolerance guarantee.}
\label{fig:cycle}
\end{figure}
The channel first pinches the flag. In block $j<n-1$ it emits one stored target, inserts the fresh source, and advances the flag. In block $j=n-1$ it applies $F^a_{n,n}$ to the $n$ source factors, emits one target, stores the remaining $n-1$, and resets the flag to zero. Typed tensor permutations and the all-input channel $F^a_{n,n}$ make this a CPTP covariant map even when $S$ and $T$ differ.

Using the \emph{final} flag, define the trace-one whole-catalyst atom
\begin{equation}
 B_a(q)=\frac1n\bigoplus_{j=0}^{n-1}\rho^{\otimes j}\otimes\theta_a(q)^{\otimes(n-1-j)}.
\end{equation}
The actual output is
\begin{align}
 \omega^a_{TC_n}&=\int\theta_a(q)\otimes B_a(q)\,d\mu_n(q),\notag\\
 \tau_n^a&=\int B_a(q)\,d\mu_n(q).\label{eq:wholejoint}
\end{align}
Its catalyst marginal is exactly \eqref{eq:cyclicstate}, and its target marginal is $T_n(a)$. The output is separable. In finite dimensions the compact convex hull of product states is closed, so the integral also admits an exact finite separable decomposition. This observation does not replace the common operational law by one finite measure valid for every input or moment order.

For a desired invariant target $\sigma$, let $e_n(\sigma)=\int D(\theta_\sigma(q),\sigma)\,d\mu_n(q)$. Replacing only the emitted factor in \eqref{eq:wholejoint} gives
\begin{align}
 D(\omega^\sigma,\sigma\otimes\tau_n^\sigma)&\le e_n(\sigma),\label{eq:producterror}\\
 D(\omega^\sigma,T_n(\sigma)\otimes\tau_n^\sigma)&\le2e_n(\sigma).\label{eq:correrror}
\end{align}
There is no factor $n$ or $\dim C_n$: every $B_a(q)$ already has trace one. This proves arbitrary target accuracy with arbitrarily small separable correlations.

\subsection{An exact positive-definite target}\label{sec:exactifier}
The same common law permits exact correction at finite $n$. Let
\begin{equation}
 V_H=\{X=X^*:\Tr X=0,\ \cU_T(h)(X)=X\ \forall h\in H\}
\end{equation}
be a real normed vector space. Put $A_n=T_n|_{V_H}$, $\kappa_n=\norm{I-A_n}_{1\to1}$ and $b_n=D(T_n(\sigma),\sigma)$.

\begin{proposition}[Restricted seed correction]\label{prop:exactifier}
Suppose $\sigma\in\cD_H(T)$, $\sigma>0$, and
\begin{equation}
 \kappa_n<1,\qquad \frac{b_n}{1-\kappa_n}<\lambda_{\min}(\sigma).\label{eq:exactcondition}
\end{equation}
Then
\begin{equation}
 \nu_n=\sigma-A_n^{-1}(T_n(\sigma)-\sigma)\label{eq:seed}
\end{equation}
is a positive-definite $H$-invariant density matrix with $T_n(\nu_n)=\sigma$. The cycle prepared with $\nu_n$ satisfies exact target and catalyst marginals, separability, and
\begin{equation}
 D(\omega^{\nu_n},\sigma\otimes\tau_n^{\nu_n})
 \le e_n(\sigma)+\frac{b_n}{1-\kappa_n}.\label{eq:correctedrisk}
\end{equation}
\end{proposition}
\begin{proof}
The Neumann series bounds $\norm{A_n^{-1}}_{1\to1}\le(1-\kappa_n)^{-1}$. The correction is traceless and $H$-invariant. For traceless Hermitian $Y$, $\norm{Y}_\infty\le\norm{Y}_1/2$, so \eqref{eq:exactcondition} proves positivity and
$D(\nu_n,\sigma)\le b_n/(1-\kappa_n)$. Linearity gives $T_n(\nu_n)=\sigma$. In \eqref{eq:wholejoint} use the \emph{corrected} seed and the triangle inequality
$D(W_n\nu_nW_n^*,\sigma)\le D(\nu_n,\sigma)+D(W_n\sigma W_n^*,\sigma)$.
\end{proof}
The inverse in \eqref{eq:seed} specifies a positive preparation state; it is not implemented as an inverse quantum channel. Both $F^{\nu_n}_{n,n}$ and the catalyst are rebuilt from that seed. The full matrix-space map can be singular, so its restriction to $V_H$ is indispensable.

Jordan decomposition within $V_H$ gives the useful uniform estimates
\begin{equation}
 \kappa_n\le2\alpha_n,\qquad b_n\le\alpha_n.\label{eq:kappa}
\end{equation}
Thus $\alpha_n<\min\{1/4,\lambda_{\min}(\sigma)/2,\delta/3\}$ ensures exact marginals and correlation distance less than $\delta$. If $V_H=0$, the correction is zero and no nontrivial inverse is required.

For $\Delta=D(\omega,\omega_T\otimes\tau)\le1$, the conditional-entropy bound of Winter~\cite[Lemma~2]{winter2016} gives
\begin{equation}
 I(T:C)_\omega\le2\Delta\log d_T+(1+\Delta)h_2\!\left(\frac{\Delta}{1+\Delta}\right).\label{eq:mutualinformation}
\end{equation}
Its dimension is the fixed target dimension, not that of the growing catalyst. Appendix~\ref{app:induction} promotes the construction to $G$ with a factor $[G:G_0]$ in catalyst dimension and no change in its actual errors or correlations. This completes Theorem~\ref{thm:classification}.

\section{Polynomial retained memory}\label{sec:memory}
The uncompressed space \eqref{eq:cyclicspace} is generally exponential in $n$. The following resource refinement concerns the same corrected protocol. Here \emph{retained memory} means the Hilbert-space dimension of the complete catalyst between uses, including its flags. Each use consumes one fresh source; $n$ indexes the catalyst construction and its preparation. Retained memory does not count temporary workspace, state preparation, charge range, or channel implementation.

Write
\begin{align}
 r_G&=[G:G_0],\qquad A=d_S+d_T,\notag\\
 B&=\binom{d_S}{2}+\binom{d_T}{2},\qquad p=A+B-1.\label{eq:memorynotation}
\end{align}

\begin{theorem}[Retained-memory bound]\label{thm:memory}
Fix $G,U_S,U_T$ and a source density matrix $\rho$. There is a finite $L\ge0$, depending only on these data and uniform over all invariant target seeds, with the following property. For every $\sigma>0$ satisfying $H_*\subseteq H_\sigma$, let $\lambda_\sigma=\lambda_{\min}(\sigma)>0$ be its actual least eigenvalue. Thus $\sigma-\lambda_\sigma\one\ge0$. For every $\delta>0$, put
\begin{align}
 K_\rho&=\frac{L d_S(2d_S-1)^2}{2},\notag\\
 \eta&=\min\{1/4,\lambda_\sigma/2,\delta/3\},\notag\\
 n&=\left\lfloor(K_\rho/\eta)^2\right\rfloor+1.\label{eq:nchoice}
\end{align}
The corrected, compressed and induced protocol has an ordinary continuous catalyst representation and an all-input covariant CPTP channel. It emits $\sigma$ exactly, returns its entire catalyst exactly, and has a finitely separable output with correlation distance less than $\delta$. Its retained catalyst Hilbert-space dimension is
\begin{equation}
 \dim C=r_GD_n,\qquad
 D_n=[z^{n-1}](1-z)^{-A}(1-z^2)^{-B},\label{eq:dimension}
\end{equation}
where
\begin{equation}
 D_n\le\binom{n+p-1}{p}.\label{eq:dimasymptotic}
\end{equation}
For $0<\delta\le\min\{3/4,3\lambda_\sigma/2\}$,
\begin{equation}
 (\dim C)\delta^{2p}\le r_G(9K_\rho^2+1)^p.\label{eq:explicitmemoryrate}
\end{equation}
Thus $\dim C=O(\delta^{-2p})$ for fixed group, source, representations and positive-definite target.

The same dimension family has a precise leading term. There are $c_{\rm dim}>0$ and $n_0\ge1$, fixed before $\delta$ and uniform over the tableau anchors used to construct its physical ranges, such that
\begin{equation}
 \left|r_GD_n-\frac{r_Gn^p}{2^Bp!}\right|
 \le c_{\rm dim}n^{p-1}\qquad(n\ge n_0).\label{eq:dimensionremainder}
\end{equation}
For the selected sample in \eqref{eq:nchoice}, this remainder applies whenever $n\ge n_0$.
\end{theorem}

\begin{figure*}[t]
\centering
\includegraphics[width=0.94\textwidth]{figures/retained_dimensions.pdf}
\caption{Retained memory of the qubit construction, $d_S=d_T=2$ and connected $G$. (a) Exact dimensions before and after compression, with the sufficient binomial bound. (b) The normalized exact count $480D_n/n^5$ approaches the leading-term value $1$; finite-$n$ corrections remain visible. Points are computed from the exact coefficient formula; lines guide the eye. Both panels use the construction parameter $n$, not measured error or an optimal-cost parameter.}
\label{fig:dimensions}
\end{figure*}
The constant $L$ is derived existentially from the fixed source and representations, uniformly over invariant seeds; it is not optimized. The prescription uses the actual $\lambda_{\min}(\sigma)$ and is numerically usable once that spectral value and a valid $L$ are supplied. A certified smaller positive spectral margin gives a conservative alternative. The square in \eqref{eq:nchoice} lies inside the floor. If $K_\rho>0$, its chosen $n$ tends to infinity as $\delta\downarrow0$, so \eqref{eq:dimensionremainder} eventually applies. The allowed case $K_\rho=0$ instead gives $n=1$ at every tolerance. Neither the sufficient rate nor the leading term is an optimal-memory lower bound.

\subsection{Fixed-source orbit risk}
Let $K=G_0$ and $H=H_\rho\cap K$. There is $L<\infty$ such that
\begin{equation}
 D(\cU_T(g)(a),a)\le L D(\cU_S(g)(\rho),\rho)\label{eq:orbitcomparison}
\end{equation}
for all $g\in K$ and all $a\in\cD_H(T)$, including singular seeds. Appendix~\ref{app:estimation} proves this using the injective derivative of the source orbit on $K/H$, an explicit Taylor estimate, and compactness away from $H$. The source is fixed: no source-uniform $L$ is claimed.

An explicit informationally complete measurement has total dual trace norm
$C_{\rm IC}=d_S(2d_S-1)^2$. Its mean reconstruction risk, nearest-orbit projection, and \eqref{eq:orbitcomparison} give
\begin{equation}
 \alpha_n\le\frac{LC_{\rm IC}}{2\sqrt n}
 =\frac{K_\rho}{\sqrt n}.\label{eq:rate}
\end{equation}
Equations~\eqref{eq:kappa}--\eqref{eq:nchoice} now give exact marginals and the required correlation bound for the actual corrected cycle.

\subsection{Compression preserving the joint output}
The removable factors are maximally mixed permutation multiplicities. All correlations with the emitted target reside in the retained factors and labels. Establishing this for the joint output is what permits exact compression of the catalytic protocol.

Fix the corrected seed $\nu_n$ and abbreviate $\theta=\theta_{\nu_n}$, $\tau_n=\tau_n^{\nu_n}$, and $\omega_n=\omega^{\nu_n}_{TC_n}$. For $j$ source factors and $k=n-1-j$ target factors, each emitted-target matrix coefficient of \eqref{eq:wholejoint} is
\begin{equation}
 X^j_{rs}=\frac1n\int\theta(q)_{rs}\,
 \rho^{\otimes j}\otimes\theta(q)^{\otimes k}\,d\mu_n(q).\label{eq:jointcoeff}
\end{equation}
It commutes with independent permutations of the stored source and target factors, for every $r,s$, not merely when $r=s$. Thus the entire output is in $\cB(T)$ tensored with the flag-diagonal permutation commutant.

The standard exact compression~\cite[Eqs.~(3)--(4), Supplemental Theorem~4]{yang2016} uses a permutation decomposition, distinct from the channel-dependent stationary sectors in the converse:
\begin{equation}
 (\mathbb C^d)^{\otimes k}\simeq
 \bigoplus_{\lambda\vdash k,\,\ell(\lambda)\le d}Q^d_\lambda\otimes M_\lambda,\label{eq:schur}
\end{equation}
where collective unitaries act only on $Q^d_\lambda$ and permutations act only on $M_\lambda$. For the combined Schur label $\alpha=(j,\lambda,\mu)$, retain $V_\alpha=Q^{d_S}_\lambda\otimes Q^{d_T}_\mu$ and discard the multiplicity $M_\alpha=M_\lambda\otimes M_\mu$. Writing $m_\alpha=\dim M_\alpha$, let $P_\alpha$ and $\widehat P_\alpha$ project onto the original and retained blocks, respectively, and define
\begin{align}
 E(X)&=\bigoplus_\alpha\Tr_{M_\alpha}(P_\alpha XP_\alpha),\label{eq:encode}\\
 R(Y)&=\bigoplus_\alpha\widehat P_\alpha Y\widehat P_\alpha\otimes\frac{\one_{M_\alpha}}{m_\alpha}.\label{eq:decode}
\end{align}
Both are all-input covariant CPTP maps. Their composition fixes the commutant, and \eqref{eq:jointcoeff} ensures
\begin{equation}
 RE(\tau_n)=\tau_n,\qquad
 (\id_T\otimes RE)(\omega_n)=\omega_n.\label{eq:jointrecovery}
\end{equation}
Consequently
$\widehat\Lambda=(\id_T\otimes E)\Lambda(\id_S\otimes R)$,
with $\widehat\tau=E(\tau_n)$, preserves the target marginal, exactly returns the encoded catalyst $\widehat\tau$, and preserves separability. The catalyst state changes Hilbert space; it is recovered as $R(\widehat\tau)=\tau_n$, not literally left unchanged by encoding. Contraction in both directions proves, for every target state $\xi$,
\begin{equation}
 D(\widehat\omega,\xi\otimes\widehat\tau)
 =D(\omega_n,\xi\otimes\tau_n).\label{eq:distancepreserve}
\end{equation}
The same recovery gives
\begin{equation}
 I(T:\widehat C)_{\widehat\omega}=I(T:C_n)_{\omega_n}.\label{eq:mipreserve}
\end{equation}
Analytically, this follows from data processing in both directions. Supplement~S3 also displays the cancellation of the discarded multiplicity entropy, which is the route used by the accepted physical-family proof.

The joint condition is essential. A maximally mixed multiplicity marginal can be recovered even when it was entangled with the emitted target; discarding that multiplicity would then destroy correlations. Also $RE$ includes cyclic-flag pinching: an unpinched global permutation twirl is not the same map. The Technical Supplement, Sections~S2--S4, gives the physical Fourier ranges, the all-operator flag qualification, and the dimension derivation. Both equalities are accepted for this actual recoverable family and its finite-component lift. They do not assert recovery of arbitrary coherences between retained labels.

\subsection{Exact dimension of this construction}
Put $s_d(k)=\sum_{\lambda\vdash k,\ell(\lambda)\le d}\dim Q^d_\lambda$, with $s_d(0)=1$. The retained dimension is
\begin{equation}
 D_n=\sum_{j=0}^{n-1}s_{d_S}(j)s_{d_T}(n-1-j).
\end{equation}
The classical Littlewood identity, discussed with its combinatorial proof in Fischer~\cite[Eq.~(1.1), Appendix~A.1]{fischer2024}, gives
\begin{equation}
 \sum_{k\ge0}s_d(k)z^k=(1-z)^{-d}(1-z^2)^{-\binom d2}.\label{eq:littlewood}
\end{equation}
Multiplying proves \eqref{eq:dimension}. Coefficientwise domination by $(1-z)^{-(A+B)}$ proves \eqref{eq:dimasymptotic}. If $B=0$, use $D_n=\binom{n+A-2}{A-1}$ directly. For the stated small-$\delta$ range, $\eta=\delta/3$ and $n\delta^2\le9K_\rho^2+1$. Since $\binom{n+p-1}{p}\le n^p$ for $n\ge1$, this gives \eqref{eq:explicitmemoryrate}. Supplement~S4 proves the leading term and the anchor-uniform remainder in \eqref{eq:dimensionremainder}, including $B=0$.

The exponent has a simple origin. For a stored $d$-level tensor block, the generating function has pole order $d(d+1)/2$, so its dimension grows with degree $d(d+1)/2-1$. Summing over the cyclic split adds one degree. Hence $p=d_S(d_S+1)/2+d_T(d_T+1)/2-1$. The chosen sample prescription has $n=O(\delta^{-2})$, giving the sufficient dimension exponent $2p$.

For qubit source and target, $p=5$, giving sufficient retained dimension $O(\delta^{-10})$. Figure~\ref{fig:dimensions} and Table~\ref{tab:dimensions} compare the two spaces for the same design parameter. Neither is asserted minimal for the specified states. The final operation consumes one fresh source per use; the $n$-copy construction is encoded in its prepared catalyst. Preparing that catalyst, implementing the channel, and temporarily decoding into the old space may require substantially larger resources. For the qubit case, the retained storage is at most $10\log_2(1/\delta)+O(1)$ logical qubits for fixed data. This restates the Hilbert-space bound in qubit units; it does not estimate gates or peak workspace.

\begin{table}[t]
\centering
\caption{Exact retained Hilbert-space dimensions for $d_S=d_T=2$ and connected $G$. These are dimensions of the stated construction, not measured errors or lower bounds on all catalysts.}\label{tab:dimensions}
\begin{tabular}{r r r}\toprule
$n$ & Uncompressed $n2^{n-1}$ & Compressed $D_n$\\\midrule
4 & 32 & 28\\
8 & 1\,024 & 308\\
16 & 524\,288 & 5\,016\\
32 & 68\,719\,476\,736 & 108\,528\\\bottomrule
\end{tabular}
\end{table}

\section{Discussion}
The surviving obstruction is the source's residual symmetry \emph{inside the connected ambient group}. Finite correlated catalysts can overcome quantitative asymmetry restrictions within that invariant set, but cannot supply a missing discrete residual mode. Full-charge separation makes this statement compatible with a rank-deficient recurrent catalyst support.

On the constructive side, a single common-law family supports estimation, exact seed correction, cyclic return, and compression preserving the joint state. The memory exponent in Theorem~\ref{thm:memory} is an upper bound for that family. No matching lower bound, practical gate count, or peak-workspace bound is established. The orbit constant may diverge as the source approaches a state with a larger stabilizer; the exactification bound also worsens as the target loses rank. Approximate return with uniform physical resource constraints and exact conversion on the rank-deficient boundary remain separate problems. Resource lower bounds for correlated catalysis require additional monotone hypotheses~\cite[Theorem~2]{rubboli2022}; their applicability to this symmetry model would have to be established before deriving a memory lower bound from them.

Yamaguchi and Tajima~\cite[Eq.~(2), Theorem~1]{yamaguchi2026} study covariant conversion of $\rho^{\otimes n}$ into an approximately product output $\sigma^{\otimes\lfloor rn\rfloor}$, without an additional returned catalyst. Even after stabilizer inclusion, their mixed-state rate is constrained by metric-adjusted quantum geometric tensors. Here the catalyst may depend on the requested tolerance, and the output need only have the desired one-system marginal. These operational questions retain different quantitative constraints. The general-resource equivalence of Ao, Philip, and Streltsov~\cite{ao2026} assumes free informationally complete measurements (A5); their Table~1 explicitly excludes group-covariant asymmetry operations from that assumption.

\section{Formal verification}\label{sec:formal}
The preserved Lean~4/mathlib development~\cite{lean2021,mathlib2020} contains 211 accepted modules. Its coverage includes the residual-symmetry criterion and qualitative small-mutual-information guarantee, and the same physical corrected, compressed and induced protocol used in Theorem~\ref{thm:memory}. The accepted refinements identify the actual minimum target eigenvalue, the exact retained coefficient and its leading term with an anchor-uniform eventual remainder, exact preservation of trace distance and mutual information for the recoverable joint family, and individual physical content, rank and row-support formulas. These statements are linked by the current claim map; distinct declarations are not represented as conjuncts of one theorem.

The named Schur-polynomial/semistandard identifications, hook-length quotient and conversion to the textbook Weyl product remain classical analytic identities outside that accepted scope. This is a formalization boundary, not a missing dependency of the accepted physical formula. Supplement~S6 separates the claims and hypotheses and identifies the preserved build records. This revision checked the supplied sources and records but did not run Lean anew. The reported combined cold build and independent final checks are retained evidence; no clean-machine replay is claimed. Formal verification certifies encoded statements, not scientific priority, physical implementation or optimality.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000066&version=1}{Palomar Catalysis record} covers Theorems~\ref{thm:classification} and~\ref{thm:memory}, plus two sector-dimension results, in a compact Hausdorff locally connected group setting. \href{https://github.com/LeanPool/lean-pool/pull/1221}{Merged Lean Pool PR~\#1221} covers four Theorem~\ref{thm:classification} declarations. The additional Lean Pool port of Theorem~\ref{thm:memory} has passed local checks. The separate \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-07-000008&version=1}{Palomar Compression record} proves preservation of quantum trace distance and mutual information for the recoverable joint output of the entrywise estimator variant, which can prepare a different target from the paper's trace-distance estimator.
\par

\section*{Contributions and availability}
Mark Gladden directed the research through EQP AI. OpenAI models contributed to hypotheses, derivations, proofs, code, literature comparison, criticism, formalization and writing. Internal critic and blinded-assessment passes were AI-assisted research controls, not external human peer review. Narrative prompts were hypothesis-generation aids, not evidence. Citation acknowledges prior work and implies neither participation nor endorsement.

Editable sources, figure data and code, the supplement, an AI assessment, current claim and source indices, finite diagnostics, all 211 accepted Lean sources and retained acceptance records accompany this revision. The complete accepted companion, whole scientific cumulative and comparison full texts are included. Exact prior inputs and the native review return are preserved separately as historical records. No public deposit is claimed.

\par\vspace{6pt}
\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\makeatletter\@addtoreset{equation}{section}\makeatother
\section{The estimation family and its finite-sample bound}\label{app:estimation}
This appendix supplies the all-input channel and the fixed-source constants used in Sections~\ref{sec:construction} and~\ref{sec:memory}. Let $K=G_0$ and $H=\{g\in K:\rho_g=\rho\}$. All target seeds below are invariant under the full subgroup $H$.

\subsection{An explicit informationally complete measurement}
In a $d$-dimensional computational basis, use the rank-one projectors onto
\begin{equation}
 \ket i,\qquad \frac{\ket i\pm\ket j}{\sqrt2},\qquad
 \frac{\ket i\pm i\ket j}{\sqrt2}\quad(i<j).
\end{equation}
Their sum is $(2d-1)\one$. Dividing by $c=2d-1$ gives a finite POVM $\{E_b\}$. With $R_{ij}=\ket i\bra j+\ket j\bra i$ and $J_{ij}=-i\ket i\bra j+i\ket j\bra i$, reconstruction duals are
\begin{equation}
 B_i=c\ket i\bra i,\qquad
 B^R_{ij,\pm}=\pm\frac c2R_{ij},\qquad
 B^J_{ij,\pm}=\pm\frac c2J_{ij}.
\end{equation}
Directly comparing diagonal and off-diagonal entries gives
$X=\sum_b\Tr(E_bX)B_b$. Every $B_b$ has trace norm $c$, so
\begin{equation}
 C_{\rm IC}:=\sum_b\norm{B_b}_1=d(2d-1)^2.\label{eq:icconstant}
\end{equation}
For a length-$n$ record $x$, let $f_b(x)$ be its empirical frequencies and $\widehat X_x=\sum_bf_b(x)B_b$. This Hermitian reconstruction need not be positive. Each frequency has variance at most $1/(4n)$; therefore, for every orbit state $\rho_s$,
\begin{equation}
 \mathbb E D(\widehat X_x,\rho_s)
 \le\frac12\sum_b\norm{B_b}_1\mathbb E|f_b-p_b|
 \le\frac{C_{\rm IC}}{4\sqrt n}.\label{eq:tomorisk}
\end{equation}
Choose $g_x\in K$ minimizing $D(\rho_{g_x},\widehat X_x)$. Compactness gives a minimizer, and the record set is finite. No continuous choice of orbit representative is required. Nearest-orbit projection gives
\begin{equation}
 D(\rho_{g_x},\rho_s)\le2D(\widehat X_x,\rho_s).\label{eq:projectionrisk}
\end{equation}

\subsection{One channel on all inputs}
Let $M_x=E_{x_1}\otimes\cdots\otimes E_{x_n}$ be the product effect. Define
\begin{align}
 E^a_{n,\ell}(X)&=\sum_x\Tr(M_xX)\,[\cU_T(g_x)(a)]^{\otimes\ell},\label{eq:rawprepare}\\
 F^a_{n,\ell}(X)&=\int_K\cU_T(g)^{\otimes\ell}
 \left(E^a_{n,\ell}\bigl(\cU_S(g^{-1})^{\otimes n}(X)\bigr)\right)\,dg.\label{eq:twirlchannel}
\end{align}
Normalized Haar measure is used. Each integrand is CPTP. Its Choi matrix is a sum of transposed positive effects tensored with density matrices; integration preserves positivity and the identity output partial trace. Hence \eqref{eq:twirlchannel} is a finite-dimensional CPTP map with a finite Kraus decomposition. Substitution $g=hr$ proves covariance on every complex input operator. This construction follows the established estimation--preparation approach~\cite{narasimhachar2014}; the same-law identity \eqref{eq:moments} is the feature needed for the present catalytic and exactification steps.

On $\rho^{\otimes n}$, the resulting law is precisely \eqref{eq:commonlaw}. For each $g$, the sum of its weights over records is one. Since $\rho_{(hg)^{-1}}=\rho_{g^{-1}}$ for $h\in H$, its mean map has $H$-invariant image. Averaging \eqref{eq:tomorisk}--\eqref{eq:projectionrisk} with $s=g^{-1}$ and conjugating source states by $U_S(g)$ gives
\begin{equation}
 \int D(\rho_{gg_x},\rho)\,d\mu_n(g,x)\le\frac{C_{\rm IC}}{2\sqrt n}.\label{eq:sourceorbitrisks}
\end{equation}

\subsection{A uniform comparison over all invariant target seeds}
Write $\mathfrak k,\mathfrak h$ for the Lie algebras of $K,H$. Choose an $\Ad(H)$-invariant Euclidean inner product on $\mathfrak k$ by compact averaging and put $\mathfrak m=\mathfrak h^\perp$. The differential of the source orbit is
\begin{equation}
 X\longmapsto-i[Q_S(X),\rho],\qquad U_A(\exp tX)=e^{-itQ_A(X)}.\label{eq:orbitderivative}
\end{equation}
Its kernel in $\mathfrak k$ is exactly $\mathfrak h$: commuting with $Q_S(X)$ is equivalent to invariance under its whole one-parameter group. No source-rank assumption is involved.

Suppose $\dim\mathfrak m>0$, choose an orthonormal basis $X_i$, and set
\begin{equation}
 A_i=-i[Q_S(X_i),\rho],\quad
 \Gamma_{ij}=\Tr(A_iA_j),\quad
 c=\frac12\sqrt{\lambda_{\min}(\Gamma)}>0,\quad
 C_A=\left(\sum_i\norm{Q_A(X_i)}_\infty^2\right)^{1/2}.\label{eq:gramconstants}
\end{equation}
For $X\in\mathfrak m$, the Hilbert--Schmidt lower bound on the first derivative and the trace-norm Taylor remainder give
\begin{equation}
 D(\rho_{\exp X},\rho)\ge c\norm X-C_S^2\norm X^2,
 \qquad
 D(\cU_T(\exp X)(a),a)\le C_T\norm X\quad(a\in\cD(T)).\label{eq:taylororbit}
\end{equation}
For the first estimate, $f''(t)=-[Q_S(X),[Q_S(X),f(t)]]$ has trace norm at most $4\norm{Q_S(X)}_\infty^2$. Integrating its remainder and using half trace norm gives the stated coefficient. The second estimate integrates the first derivative and uses only $\norm{a}_1=1$, so it is uniform even over singular seeds.

The closed-subgroup theorem and the inverse-function theorem give a quotient chart $X\mapsto\exp XH$ near the identity coset of $K/H$, with some radius $r_0>0$. This uses the full subgroup $H$, which need not be connected. Choose
\begin{equation}
 r=\min\{r_0/2,c/(2C_S^2)\},\qquad N_r=\exp(B_{\mathfrak m}(r))H.
\end{equation}
For $g=\exp Xh\in N_r$, invariance of both $\rho$ and $a$ under $h$ reduces their displacement ratio to \eqref{eq:taylororbit}, at most $2C_T/c$. If $K\setminus N_r$ is nonempty, let
\begin{equation}
 b_0=\min_{g\in K\setminus N_r}D(\rho_g,\rho)>0,
 \qquad L=\max\{2C_T/c,b_0^{-1}\}.\label{eq:orbitconstant}
\end{equation}
The minimum is positive because its compact domain is disjoint from the exact zero set $H$. Off $N_r$ a target distance is at most one. If the complement is empty take $L=2C_T/c$. If $\mathfrak m=0$, connectedness of $K$ gives $H=K$, and $L=0$ works. This proves \eqref{eq:orbitcomparison} in every case used here.

The constants are determined by fixed mathematical data, a quotient-chart radius, and a compact minimum; they are not advertised as optimized numerical constants for an unspecified group. For a $U(1)$ qubit source $(\one+aX)/2$ and a unit transverse target, the displacement ratio is $1/a$. Thus the source dependence cannot simply be dropped. Nor can \eqref{eq:orbitcomparison} be imposed over all disconnected $G$ on seeds invariant only under $H_*$: a source invariant under a nontrivial finite-group element can have a target which is not.

Combining \eqref{eq:sourceorbitrisks} with \eqref{eq:orbitcomparison} proves \eqref{eq:rate}. For completeness, if $Y\in V_H$ is nonzero, its positive and negative parts are $H$-invariant and have equal trace $t=\norm Y_1/2$. Dividing them by $t$ produces invariant states. Applying \eqref{eq:uniformrisk} to these two states yields $\norm{(I-T_n)Y}_1\le2\alpha_n\norm Y_1$, proving \eqref{eq:kappa}. This joins the estimator, the inverse correction, and the cycle using one and the same law.

\section{Inducing the actual protocol to a disconnected group}\label{app:induction}
A compact Lie group has finitely many components. Set $K=G_0$, $Q=G/K$, and choose representatives $r_q$, with $r_e=e$. Suppose a $K$-covariant protocol uses a catalyst $C_0$ with representation $V_0$, and define
\begin{equation}
 C_G=\bigoplus_{q\in Q}C_0,\qquad
 k(g,q)=r_{gq}^{-1}gr_q\in K,\qquad
 V_G(g)\ket{q,v}=\ket{gq,V_0(k(g,q))v}.\label{eq:inducedrep}
\end{equation}
The cocycle identity
$k(g_1g_2,q)=k(g_1,g_2q)k(g_2,q)$ proves the representation law. The block permutation is unitary; local constancy of the finite coset label and continuity of $V_0$ prove continuity. This is the standard induced-representation mechanism underlying finite homogeneous-space reference constructions; see also G\l{}owacki, Loveridge, and Waldron~\cite{glowacki2023}.

Pinch the component label. In block $q$, use the channel
\begin{equation}
 (\cU_T(r_q)\otimes\id)\circ\Lambda_0\circ
 (\cU_S(r_q^{-1})\otimes\id),\label{eq:inducedchannel}
\end{equation}
retaining label $q$. It is CPTP. When the input is transformed by $g$, the label becomes $gq$, and pulling the source back by $r_{gq}$ leaves the common $K$-action $k(g,q)$ on source and catalyst. Covariance of $\Lambda_0$ transports it to the output. The target identity $r_{gq}k(g,q)=gr_q$ then proves full $G$-covariance. Both sides erase cross-label inputs, so the identity holds on all matrices.

Initialize the catalyst entirely in the identity component block, in state $\tau_0$. On the actual input, \eqref{eq:inducedchannel} is exactly $\Lambda_0$. Its complete catalyst returns, the target state is unchanged, and the joint state is merely embedded isometrically. Separability, trace distances, and mutual information are preserved. Applying this to the \emph{already compressed} protocol multiplies the retained dimension by $[G:G_0]$. An extension of $V_0$ on the original space is neither assumed nor needed.

\clearpage
\begingroup\small
\setlength{\bibsep}{1.5pt plus 0.3pt}

\endgroup
\end{document}